\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,graphicx,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Memory for ordered queries},
pdfsubject={Information theory, sequence learning and random access}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\newcommand{\eps}{\varepsilon}

\newcommand{\logb}{\log_2}

\newcommand{\bent}{h_{\mathrm b}}
\newcommand{\tv}{d_{\rm TV}}
\newcommand{\law}{\mathcal L}
\newcommand{\mi}{\mathcal I}
\newcommand{\post}{\mathcal P}

\newcommand{\cX}{\mathcal X}
\newcommand{\bbar}{\overline B}
\newcommand{\cC}{\mathcal C}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Memory for ordered queries\par}
\vspace{.42em}
{\large What to retain when the question concerns several past inputs\par}
\vspace{.48em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
A sequence is compressed before a reader specifies which positions matter and what to compute from them. Can the encoder exploit correlations between the answers better than a representation of each position separately? We give an exact asymptotic answer for independent letters from a finite alphabet, bounded query size, arbitrary finite decision tasks and maximum risk over fixed address tuples. The encoder may use an unrestricted global code. Its performance can be matched by assigning distributions of single-position posteriors along the sequence and combining only the queried posteriors. A constant assignment can be strictly suboptimal even for fair bits. The proof converts constraints on distinct positions into constraints allowing repeated uses of a common channel. We apply this result to a finite recurrence after several arbitrarily separated edits, obtaining a fixed-error formula with finite approximations. For a permutation recurrence, remembering all answers to one omission can leave almost every answer to two omissions undetermined. We compute the exact additional rate at any pair error when single omissions must remain reliable, and test the construction after learning the recurrence from intact sequences. On a three-state affine recurrence, raw exchangeability forces chance terminal accuracy at every fixed rate below lossless indexing. An order-sensitive change of variables recovers a strict advantage with uniform local rates. A finite minimax rule equalizes omission errors, and two-step training of a real recurrence admits a reflection that reverses its odd-length predictions.
\end{abstract}

\section{Why remember more than the correct answers?}
A cursor occupies one of $k\ge 2$ locations. Each token moves the cursor by a permutation. Suppose that after reading an entire story a system gives the correct final location. It can also say where the cursor would have finished had \emph{any one} token been omitted. Can it answer the same question about two omissions?

Take the initial location and the permutations independently and uniformly. For any pair of distinct positions, even seeing the final location and \emph{all} single-omission answers leaves optimal success at $2/k$, when the initial location is unavailable separately after encoding. At $k=3$ one more bit per token suffices to answer every pair. At general $k$ the extra rate for reliable pairs is $\logb((k-1)!)$ bits per token. The missing information is the action of each permutation on states that no single omission has tested.

\smallhead{A representation question.}
One might train a separate predictor for each kind of question, code their answers together, or store a lossy version of the trajectory. We instead optimize over every way to encode the whole sequence into a given number of bits. The representation theorem below eliminates dependence on sequence length from the underlying decision problem. It retains two freedoms that matter, the order of the requested positions and the choice of a shared coding policy before the request is known.

\section{A finite test for the storage region}\label{sec:ordered}
Let $X_1,\ldots,X_n$ be iid with law $\pi$ on a finite set $\cX$. Discard zero-mass letters. For each of finitely many tasks $q$, fix an arity $1\le r_q\le t$, a finite decision set $A_q$, and a loss $\ell_q:\cX^{r_q}\times A_q\to[0,1]$. A request supplies $q$ and arbitrary positions $i_1<\cdots<i_{r_q}$, after encoding. The decoder has the message and independent public coins but no access to the original inputs. It may randomize. For a code let
\[
 d_q(n)=\max_{i_1<\cdots<i_{r_q}}\E\,
       \ell_q(X_{i_1},\ldots,X_{i_{r_q}},\widehat a).
\]
A rate $R$ and risks $(D_q)$ are attainable if the message has fixed length at most $nR+o(n)$ bits and $\limsup_n d_q(n)\le D_q$. The positions are chosen without seeing the word or the coins. We require a guarantee for each tuple. We make no guarantee for an address chosen after reading the message, or of simultaneous success on all tuples. Time, training and public tables are uncharged. All logarithms in information quantities are base two.

\smallhead{The local decision.}
A signal about one letter induces a distribution $\mu$ of its posterior $p\in\Delta(\cX)$. Its barycenter must be $\pi$. Conversely every such distribution is realized by the joint law $\Pp(X=x,dp)=p(x)\mu(dp)$. Write $\post_\pi$ for these distributions and put
\[
 \mi(\mu)=H(\pi)-\int H(p)\,\mu(dp),\quad
 B_q(p_1,\ldots,p_r)=\min_{a\in A_q}
              \sum_{x\in\cX^r}\ell_q(x,a)\prod_{j=1}^r p_j(x_j).
\]
Let $\bbar_q(\mu_1,\ldots,\mu_r)$ be the expectation of $B_q$ for \emph{independent} draws from these laws. The functions are continuous in the weak topology on the compact spaces in question. The integral $\bbar_q$ is linear in each law separately.

\smallhead{Two versions of a finite test.}
Choose an integer $L$ and a random list of $L$ laws $\mu_1,\ldots,\mu_L\in\post_\pi$. This randomness represents a common policy drawn before observing the word. Require
\begin{align}
  L^{-1}\sum_{j=1}^L\mi(\mu_j)&\le R
          &&\text{almost surely},\label{eq:cost}\\
  \E\,\bbar_q(\mu_{j_1},\ldots,\mu_{j_r})&\le D_q
          &&\text{for each allowed list of cells and each task}.\label{eq:risk}
\end{align}
The \emph{distinct} test uses $j_1<\cdots<j_r$. The \emph{repeat} test uses $j_1\le\cdots\le j_r$. In a repeated cell we independently draw from the \emph{same} posterior law for different addresses. A single latent signal reused twice would give a different test. The cost constraint is on every realized list. Averaging it over public policies can turn a fixed-length problem into a different problem.

\begin{theorem}[Ordered representation]\label{th:main}
The following are equivalent. Write $\Delta=\Delta(\cX)$ and $\mathcal V$ for the compact space of joint laws on $[0,1]\times\Delta$ with uniform position and conditional posterior barycenter $\pi$ almost everywhere.
\begin{enumerate}
\item $(R,D)$ is attainable.
\item The distinct test is feasible at $(R,D)$ for every $L$.
\item For every $\eps>0$ there is some $L$ for which the repeat test is feasible at rate $R+\eps$ and each risk $D_q+\eps$.
\item There is a law $Q$ on $\mathcal V$ and a jointly Borel profile $\mu(v,u)\in\post_\pi$ for $u\in[0,1]$ with
\[
 \int_0^1\mi(\mu(v,u))\,du\le R\quad Q\text{-almost surely},\qquad
 \E_Q\bbar_q(\mu(v,u_1),\ldots,\mu(v,u_{r_q}))\le D_q
\]
for every task and \emph{every} $0\le u_1\le\cdots\le u_{r_q}\le1$. Ties draw independently conditional on $v$.
\end{enumerate}
The tests in the third condition can use finite signals and finitely many public choices. The encoding can be done a block at a time with block length independent of $n$ at any fixed slack. Reading a requested tuple then uses at most $t$ encoded blocks.
\end{theorem}

For the pointwise continuum argument see Section~\ref{sec:continuum}. For a natural order separation see Section~\ref{sec:affine}. Thus arbitrary coding across the sequence cannot outperform the following idealization in the limit. Choose a joint allocation of signal qualities along the sequence, pay mutual information for each local experiment and make the Bayes decision only on the requested signals. This is an equality of optimal risks. It does not require that the trained state of a particular encoder have this form.

\subsection{How a family of independent signals can be coded}\label{sec:sim}
We record a construction used both for the theorem and for dependent block variables later. For a finite signal channel $W(u\mid x)$ on $\cX$, suppose a string of $m$ inputs has empirical distribution close to $\pi$. For any slack $\eta>0$, the encoder can simulate the signals using $m(I_\pi(X;U)+\eta)+O(\log m)$ bits so that the following property holds. Conditional on \emph{any} such input string, at any at most $t$ distinct locations the output law is within $o(1)$ in total variation of the corresponding product of rows of $W$. The randomness here includes the public codebook. The neighborhood of $\pi$ can be fixed sufficiently small for $\eta$. All alphabets and $t$ are fixed.

Indeed, for each input type $p$ round every row of $W$ to the actual multiplicity $mp(x)$, keeping zero entries zero. The rounded channel $W_m$ has uniformly vanishing row discrepancy. Draw public output strings independently from the uniform type class of $pW_m$. For a fixed input string a draw has joint type $pW_m$ with probability at least
\[
                    (m+1)^{-C}\,2^{-mI_p(X;U_m)}
\]
by the multinomial type bounds. The mutual information in the exponent is at most $I_\pi(X;U)+\eta/2$ for sufficiently large $m$. Send the input type and the first successful index in a book of size $\lceil2^{m(I_\pi+\eta)}\rceil$, allowing a failure symbol. The failure probability tends to zero uniformly. Conditional on success the selected output is uniform over the compatible class. At occurrences of a common input letter it samples a multiset without replacement. Coupling to sampling with replacement costs at most $\binom t2/\min_x mp(x)$. Different input letters use independent arrangements. This proves the assertion. The method is standard type coding as in empirical coordination~\cite{coord}. Here we need its marginal guarantee conditional on an arbitrary typical string.

\smallhead{Repeat test implies achievability.}
Partition the sequence into $L$ nearly equal consecutive cells. Conditional on the public choice, assign the prescribed channel independently within each cell using the construction above. Atypical strings receive a failure symbol. Each probability of atypicality tends to zero by the law of large numbers. Integrating the uniform simulation bound over the input, any fixed tuple sees asymptotically independent signals from the prescribed channels conditional on the policy. Evaluating the corresponding Bayes rule gives~\eqref{eq:risk}. Equation~\eqref{eq:cost} controls actual maximum length, including padding. For fixed slack one can split each cell into separate long but fixed size coding blocks and store the short leftover raw, simulating its signals directly. Only failures among the at most $t$ queried blocks matter. Let the slack tend to zero by diagonalization.

Finite approximations suffice. Partition the posterior simplex into small cells and replace each draw by its conditional mean within its cell. This preserves the barycenter and reduces information by concavity. The loss changes by at most $t$ times the maximal cell diameter in total variation, by coupling. With a finite list of constraints a finite public mixture suffices by convexity in the distribution of lists, or by empirical approximation. One can equivalently work on a fine rational grid by randomly rounding each posterior to surrounding vertices with the same conditional mean. The entropy cost of that version tends to zero by uniform continuity.

\subsection{Why a global code must pass the distinct tests}\label{sec:converse}
We give the conditioning argument since posterior independence cannot be assumed. For $r$ variables their total correlation is the sum of the marginal entropies minus the joint entropy. It equals relative entropy from the joint law to the product of the marginals. We use the higher-order correlation rounding principle~\cite{round} in the following elementary form.

\begin{lemma}[Conditioning on few letters]\label{lem:pin}
Given arbitrary data $V$ and $n$ finite variables, reveal to the decoder the values at $J$ random locations sampled independently with replacement, where $J$ is uniform on $\{0,\ldots,h-1\}$. Include $J$ and the locations in the conditioning variable $V'$ along with $V$. For an independent uniform list of $r$ indices sampled with replacement, the expected total correlation under the conditional law given $V'$ is at most
\[
                 \binom r2\logb|\cX|/h .
\]
\end{lemma}
\begin{proof}
Let $a_j$ be the average conditional entropy of a new uniformly indexed variable given $V$ and $j$ independent uniform samples, all involved addresses known. By the entropy chain rule the desired expectation at $J=j$ is $\sum_{\ell=0}^{r-1}(a_j-a_{j+\ell})$. Averaging telescopes and $0\le a_j\le\logb|\cX|$.
\end{proof}

Take $V$ to contain the message and public coins, exposing any private encoder randomness too as independent coins chosen in advance. Use $h=\lfloor\sqrt n\rfloor$. For fixed $L$ divide the positions into consecutive nearly equal cells. For any list of distinct cells, sample one index uniformly in each, independently. This conditioning on address cells increases the preceding bound by at most $(2L)^r$. By Pinsker's inequality and Jensen the expected total variation from the product of posteriors tends to zero.

Let $p_i$ be the conditional law of $X_i$ given $V'$. Within each cell $j$, form the empirical distribution $\mu_j$ of the $p_i$'s. The risk of the original decoder averaged over the designated addresses is at least that of the optimal decoder given $V'$ and the addresses. Replacing the conditional joint law by the product costs $o(1)$. Averages over addresses in different cells now factor exactly. Therefore
\[
                  \E\,\bbar_q(\mu_{j_1},\ldots,\mu_{j_r})\le D_q+o(1).
\]
The barycenter in each cell converges in probability to $\pi$ since it is the conditional expectation of the empirical input frequencies, which converge in mean.

\smallhead{Why the information budget holds for each realized list.}
Evaluate entropy at a realized value of $V'$. Freeze the independent coins, sample count and sample addresses. The remaining messages, including the extra letters, take at most $2^{nR+o(n)}$ values. Except with vanishing probability their realized mass is at least $2^{-n(R+\gamma)}$ for any fixed $\gamma>0$. With high probability over the original word, its mass is at most $2^{-n(H(\pi)-\gamma)}$. The conditional probability of this typical set tends to one in probability. Consequently, except on a set of vanishing probability, the posterior gives almost all mass to atoms of probability at most $2^{-n(H(\pi)-R-2\gamma)}$. The sum of the $n$ posterior marginal entropies bounds the joint posterior entropy above. Dividing by $n$ and letting $\gamma$ decrease proves~\eqref{eq:cost} in the limit. More precisely, any fixed positive violation has probability tending to zero.

Take a weakly convergent subsequence of the distributions of the lists, possible by compactness. The limit satisfies the barycenter, cost and risk requirements by continuity. This gives the distinct test at the original rates. The argument also works for a sequence of block inputs whose empirical frequencies converge to the same $\pi$ on each cell and whose typical atom masses are at most $2^{-n(h_0-o(1))}$. The cost on the right of~\eqref{eq:cost} then becomes $R+H(\pi)-h_0$. A message may depend on extra data correlated with these inputs, since its conditional likelihood given an atom is at most one.

\subsection{From separated cells to all positions}\label{sec:rounding}
A tuple of neighboring positions has negligible weight in the random-address argument. Ignoring such tuples in the result would change the operational question. We bridge the gap by passing to a coarser partition at a suitable scale. Averaging over arbitrary permutations instead would lose the order of the roles.

\begin{lemma}[Removing the distinctness restriction]\label{lem:ordered}
Fix $0<\delta<1/2$, and partition the posterior simplex into $K$ Borel sets of total variation diameter at most $\gamma$. Choose integers $J\ge t$ with $J\ge2$ and $T\ge1$. Suppose the distinct test holds at $L=B_0J^T$, where $B_0\ge 2/\delta$. Then some repeat test holds with rate at most $R/(1-\delta)$ and risks at most
\[
                    D_q+t\left(\gamma+
                      \delta^{-1}\sqrt{JK/T}\right) .
\]
\end{lemma}
\begin{proof}
Group consecutive cells into $B_0$ equal intervals and refine each into $J$ equal children at each step, down to single cells. Write $\nu_A$ for the average of the original posterior laws in a node $A$. Let $v_A$ be its vector of masses on the $K$ sets. At every level take the mean squared Euclidean norm of these vectors, averaging also over the public list. This energy is at most one. Its increment is the mean of $\|v_C-v_A\|_2^2$ for children $C$ of parents $A$, by expansion about the mean. At some fixed level the increment is at most $1/T$. For that level, with $B$ parents,
\[
 \E\,\frac1B\sum_A \max_{C\text{ child of }A}\|v_C-v_A\|_1
            \le\sqrt{JK/T}.
\]
In any comparison of one draw from the parent with one from a child we can couple the partition cells with disagreement at most $\|v_C-v_A\|_1$. On agreement, posterior distance is at most $\gamma$. Thus replacing a child law by its parent changes a product decision risk by at most $\gamma+\|v_C-v_A\|_1$ in that argument.

Choose a nonwrapping start uniformly among all possible starts and retain a consecutive run of $B'=B-\lfloor\delta B\rfloor$ parents. This shift is a public choice, independent of the list. Use the parent laws in the retained order. Every new position ranges over at least $\delta B$ original parents, so its expected maximal discrepancy is bounded by $\delta^{-1}\sqrt{JK/T}$. The realized information cost averaged over retained cells is at most $R/(1-\delta)$ by nonnegativity and linearity in the laws.

For any weakly increasing list of retained cells, assign repeated occurrences to distinct children in increasing order. For each fixed shift this child assignment depends only on the request. Draw one uniform original position in each assigned child. The resulting original indices are strictly increasing, so the distinct test applies after averaging over the original public choice. By separate linearity the same bound holds for the child laws. Coupling back to the retained parents and summing the discrepancies proves the result.
\end{proof}

Take $\delta$ small, then $\gamma$ small, then $T$ large. This proves the missing finite implication of Theorem~\ref{th:main}. It also gives a finite approximation for any positive slack. A grid of posterior values and discretized probabilities suffices to that accuracy. To enforce a barycenter exactly, a law with mean $p$ close to $\pi$ can be diluted by a mass $\lambda$ on a single posterior so that $(1-\lambda)p\le\pi$ entrywise. The needed $\lambda$ tends to zero for fixed full-support $\pi$. The resulting search can be extremely large.

\subsection{A pointwise continuum of posterior laws}\label{sec:continuum}
The last condition in Theorem~\ref{th:main} is a spatial distribution of posterior laws, a Young measure with a common random policy. The choice of a representative matters at every address. We prove this equivalence separately to account for tied addresses and both endpoints.

\textbf{Sufficiency.} For each integer \(L\), average the laws along the \(L\) consecutive intervals of length \(1/L\). This keeps the per-policy information cost by affinity. Separate linearity of the decision integrals gives the distinct-cell test, since uniform positions in disjoint successive cells are ordered. The finite equivalence applies.

\textbf{Necessity, averaged inequalities.} Take finite repeat-test policies with slacks tending to zero from the finite equivalence. A realized step profile gives a probability \(v(du,dp)=du\,\mu(u,dp)\) on the compact product \([0,1]\times\Delta\). Such measures lie in the compact metrizable space \(\mathcal V\) with first marginal Lebesgue and with \(\int \psi(u)(p-\pi)v(du,dp)=0\) for every continuous \(\psi\). These are closed constraints and encode the barycenter almost everywhere. Pass to a weakly convergent subsequence of the laws of these profile measures, with limit \(Q\). Since \(H(\pi)-\int H(p)\,dv\) is continuous, the rate constraint holds \(Q\)-almost surely.

Let \(r=r_q\). For every continuous nonnegative test function \(\xi\) on the position cube supported inside the strictly increasing region, one has \[
 \int Q(dv) \int \xi(u_1,\ldots,u_r) B_q(p_1,\ldots,p_r)
                      \prod_{i=1}^r v(du_i,dp_i)
 \ \le\ D_q \int \xi(u)\,du .
\] This holds with slack by the step-profile comparison even for positions in the same cell, then passes to the limit by continuity of product measures. Disintegrate \(v(du,dp)=du\,\mu_0(v,u,dp)\). The inequality against all such tests gives the required bound for Lebesgue-almost every strictly increasing tuple. This uses the original decision \(B_q\) on posterior vectors under the product, never a shared posterior draw.

\textbf{Constructing values at every point.} For \(u<1\) let \(I_h(u)=[u,u+(1-u)/h]\). For \(u=1\) take \(I_h(1)=[1-1/h,1]\). Define \[
 \mu_h(v,u,dp)=v(I_h(u),dp)/|I_h(u)|,\qquad
 K_h(u)=Q(dv)\mu_h(v,u,dp).
\] Each \(K_h(u)\) is a coupling on \(\mathcal V\times\Delta\) with first marginal \(Q\) and posterior barycenter \(\pi\) conditional on \(v\). These conditions define a compact metrizable set by the same continuous-test argument. The maps in \(u\) are Borel, by integration of Borel functions.

For each \(u\) take a \textbf{Borel} weak cluster point \(K(u)\) of the sequence \(K_h(u)\). For clarity, fix nested refining finite Borel partitions of the compact space of couplings with diameters tending to zero. In the first partition choose the first atom containing infinitely many sequence elements, then take the first such child recursively. All these choices are Borel by the countable form of the infinitely-often predicate. Picking successive sequence elements from the selected atoms with increasing indices gives a converging Borel subsequence at each \(u\).

Disintegrate \(K(u)=Q(dv)\mu(v,u,dp)\) jointly measurably, replacing exceptional non-laws or incorrect barycenters by \(\delta_\pi\). One direct version uses nested finite generating partitions of \(\mathcal V\). At each cell \(C\) of positive \(Q\)-mass take \(K(u)(C,dp)/Q(C)\), and use the weak limit along the cell sequence when it exists. For each fixed \(u\), conditional expectations of a countable dense family of continuous test functions on \(\Delta\) converge \(Q\)-almost surely by the martingale convergence theorem. This gives the asserted joint kernel and the needed conditional law separately at every \(u\). The initial disintegration of \(v\) can similarly use dyadic intervals on \([0,1]\).

By one-sided Lebesgue differentiation for the same countable family and Fubini, for almost every \(u\) the averages \(\mu_h(v,u)\) converge weakly to \(\mu_0(v,u)\) for \(Q\)-almost every \(v\). Thus \(K(u)=Q(dv)\mu_0(v,u,dp)\) for almost every \(u\), by dominated convergence. The replacement leaves the rate bound intact almost surely.

\textbf{Independent repeated draws.} The map on \(r\) such couplings defined by \[
 (Q\mu_1,\ldots,Q\mu_r)\longmapsto
 \int Q(dv)\int B_q(p_1,\ldots,p_r)\prod_j\mu_j(v,dp_j)
\] is separately continuous for weak convergence. Approximate \(B_q\) uniformly by finite sums of products of continuous functions. With all other kernels fixed, each term reduces to integrating \(f(p)h(v)\) with \(f\) continuous and \(h\) bounded measurable. Approximate \(h\) in \(L^1(Q)\) by continuous functions, using the common marginal for a uniform error bound. Joint continuity is unnecessary and generally fails.

Fix any deterministic weakly increasing tuple. Use independent draws of positions from the respective \(I_{h_i}(u_i)\). The averaged comparison bounds the resulting product decision integral by \(D_q\) plus the probability of violating strict order, since losses are bounded by one. Degeneracies of positive-measure exceptional tuples cannot occur under these continuous position laws. Use the selected subsequences for each coordinate \textbf{in iterated limits}, one index at a time. For unequal coordinates the intervals are eventually separated. Among equal coordinates below 1 take the leftmost occurrence to its limit first, then the next, continuing left to right. For ties at 1 take the rightmost first and proceed right to left. For each tied consecutive pair the probability of inversion then tends to zero, since the first shrinking coordinate approaches the shared endpoint while its neighbor has a continuous law on the required side. A union bound over consecutive pairs suffices. Separate continuity gives exactly the product decision integral of the selected limiting kernels, including repeats, with bound \(D_q\). This proves the pointwise theorem.
\smallhead{A smaller finite comparison.}
In Lemma 3, replacing the squared Euclidean histogram potential by entropy changes the discrepancy term from \(\sqrt{JK/T}\) to \[
                  \sqrt{\frac{J\ln K}{2T}} .
\] Here \(K\) is the number of bins and \(\ln\) is natural. For a parent \(A\), child \(C\) and histogram vectors \(v_A,v_C\), the average divergence \(D_{\rm KL}(v_C\Vert v_A)\) over uniform children is \(H(v_A)-E_C H(v_C)\) in nats. These increments telescope to at most \(\ln K\) over the whole tree after the parent and policy averages. At some level the mean divergence is at most \(\ln K/T\). The largest child TV discrepancy has mean at most \(\sqrt{J\ln K/(2T)}\) by Pinsker, maximum bounded by sum of squares, and Jensen. Maximal coupling pays this TV probability plus the within-bin diameter \(\gamma\). The nonwrapping shift and increasing distinct child assignment of Lemma 3 therefore give rate \(R/(1-\delta)\) and risk at most \[
                     D_q+t\!\left(\gamma+\delta^{-1}
                                \sqrt{J\ln K/(2T)}\right).
\]

\section{When does a single channel suffice?}\label{sec:order}
Suppose each task may be asked in every permutation of its roles with the same bound. Equivalently we require the same performance for all \emph{ordered} tuples of distinct indices, including tuples not presented in increasing address order. In this case one random law $\mu$ suffices. More precisely, $\mi(\mu)\le R$ almost surely and $\E\bbar_q(\mu,\ldots,\mu)\le D_q$ characterize feasibility. In a repeat test sample cells independently and uniformly. Sort them for the test and permute the roles accordingly, resolving tied cells in a predetermined order. By separate linearity, averaging gives precisely the risk at the mean law of the cells for that policy. Its information cost is unchanged. Take limits. Conversely, use one cell.

\smallhead{Two sharp checks.}
For fair bits let $z_R\in[0,1]$ solve $1-\bent((1-z_R)/2)=R$ at $0\le R\le1$, where $\bent$ is binary entropy. For a posterior law let $b(\mu)=\E|2p(1)-1|$. By entropy concavity, $b(\mu)\le z_R$ at cost at most $R$. Given independent posteriors, the conditional mean of the product of $r$ signs is the product of their means. Optimal success for parity is therefore $(1+z_R^r)/2$ and for the whole tuple it is $((1+z_R)/2)^r$. A binary symmetric channel of crossover $(1-z_R)/2$ realizes both values. These are fixed-$r$ conclusions. Classical constructions for parity based on covering codes are already given in~\cite{dm}. The point of the representation theorem is that it applies without a special formula for the Boolean function.

\subsection{A strict advantage from keeping order}
Return to \emph{increasing} addresses. Consider one decision task on 32 fair bits. A reader supplies two guesses, one for the first bit and one for the parity of the 32. Give the first answer weight $1/3$ and the parity weight $2/3$ in the sum of their zero-one losses. Use the maximum of this expected weighted loss over fixed increasing tuples. Call a representation exchangeable if the random posterior measure of the entire input given the state and public coins is invariant in law under every permutation of coordinates. This allows the decoder to know and exploit the address order.

\begin{proposition}\label{pr:order}
At rate $3/5$, every exchangeable representation has limiting upper worst-tuple accuracy below $64.17\%$. The same bound holds for one-cell policies. A two-part encoder using only raw bits, majority votes and a public coin attains at least $64.66\%$ for every tuple.
\end{proposition}
\begin{proof}
For an exchangeable representation the optimal posterior risk is identical for every ordered tuple of distinct indices, since coordinate permutations carry one such decision to the other. Thus the unrestricted-role bound applies. For one-cell policies it holds directly. At $R=3/5$ the accuracy is bounded by
\[
           \tfrac12+z_R/6+z_R^{32}/3<.6417 ,
\]
since $z_R<.842$ by substitution. This comparison is also certified by integer arithmetic in the companion code.

Split the word into equal halves. With probability $21/26$ store the first half exactly and the second in groups of five using one majority bit per group. With remaining probability reverse the allocation. Round lengths and retain remainders raw, costing $O(1)$ extra bits. The lossy half gives bias $3/8$ for each bit, by counting ties among the other four. Guess parity exactly if all 32 addresses are in the raw half, and otherwise use an independent fair guess. For any tuple meeting the first half the first address is in it. Thus the first-bit bias is at least $21/26+(5/26)(3/8)$ and parity bias is nonnegative. For a tuple wholly in the second half, the first-bit bias is at least $5/26+(21/26)(3/8)$ and parity bias at least $5/26$. Both cases give accuracy at least $269/416=.6466346\ldots$.
\end{proof}

The letters are iid, the rate is fixed for each realized code, and no request is supplied to the encoder. The asymmetry comes solely from the ordering rule for the future decision. Giving the decoder a position feature after a permutation-invariant compression cannot in general replace an order-sensitive allocation before compression.

\section{Arbitrary edits to a finite computation}\label{sec:edits}
Consider iid letters $X_i$ from a finite alphabet $\Sigma$ with all probabilities positive. Their product is computed by a surjective map $\phi:\Sigma^*\to M$ into a finite monoid with identity, satisfying $\phi(uv)=\phi(u)\phi(v)$. We use reading order here. For a finite recurrence this product can be the entire induced transition at every starting state. For a fixed $t$ a query applies at most $t$ nondefault actions at distinct original addresses. Each action is from a fixed finite set of letter maps that includes the identity. Overwrites specify a new letter. Omission uses a neutral letter when available. The answer is the edited product. No original symbols are included in the request.

Assume $t\ge1$ and at least one nondefault action. Let $d(R)$ be the infimum of the limiting upper maximum fixed-request error, with $nR+o(n)$ retained bits. A fixed error allowance is significant here. With a vanishing allowance one can recover fixed block profiles by a union bound. At fixed positive error this can fail even for two edits. In particular, the probability that two local answers are both correct is generally below the accuracy of either. We give a formula allowing arbitrary distances and noncommuting updates.

\subsection{A finite alphabet of local experiments}
Choose an idempotent $e$ in the smallest nonempty two-sided ideal of $M$. The ideal exists since the product of any two ideals lies in their intersection. A positive power of any of its elements gives an idempotent by eventual periodicity. Then $G=eMe$ is a group with identity $e$. Indeed for every $g\in eMe$ minimality gives $agb=e$ for some $a,b\in M$, hence $(eae)g(ebe)=e$. Every factor of a product equal to the identity in a finite monoid is invertible. Fix a nonempty word $z$ of product $e$. If $e=1$, a positive power of a letter suffices.

Starting at $e$, multiply on the right by successive letters. On $eM$ this finite walk is irreducible. From any state $s$, multiply by $e$ and then the inverse in $G$ of $se$ to return to $e$. All these products have word representatives. Let $p$ be the period, $\cC$ the class containing $e$ for the walk sampled at multiples of $p$, and $\sigma$ its stationary law on that class. Choose positive multiples $b,a$ of $p$ with $2a<b$. Write
\[
 \eta_a=\max_{s\in\cC}\tv(P^a(s,\cdot),\sigma),\qquad
 \rho_a=\Pp(\text{a length-}a\text{ word contains no copy of }z).
\]
Here $P$ is the one-letter transition matrix, and $\tv$ is total variation. Both quantities decay exponentially along these multiples by finite-state mixing and disjoint trials.

The auxiliary source letter $V=(S,W)$ consists of an independent $S\sim\sigma$ and a word $W$ of $b-a$ iid letters. A local request $u$ may mark only the first $b-2a$ positions. Give it the group value
\begin{equation}\label{eq:local}
       F_u(S,W)=\big[S\phi(uW)e\big]\,\big[S\phi(W)e\big]^{-1}.
\end{equation}
The ordered tasks are all lists of nonempty local requests $(u_1,\ldots,u_r)$ using at most $t$ marks altogether. The target on $r$ distinct auxiliary letters is the group product
\[
                        F_{u_1}(V_1)\cdots F_{u_r}(V_r).
\]
Let $d_{b,a}(s)$ be the optimal maximum error of Theorem~\ref{th:main} for these tasks on an \emph{iid} sequence of $V$'s at $s$ bits per auxiliary letter. In particular one may use the finite tests of that theorem.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\i in {0/1,4/2,8/3}{
\draw[fill=navy!6,draw=navy] (\x,0) rectangle +(2.3,.75);
\draw[fill=pine!9,draw=pine] (\x+2.3,0) rectangle +(.85,.75);
\node at (\x+1.15,.375) {edit $u_{\i}$ in $V_{\i}$};
\node at (\x+2.725,.375) {\scriptsize guard};
\draw[->,pine,thick] (\x+1.575,0)--(\x+1.575,-.5);
\node[navy] at (\x+1.575,-.8) {$F_{u_{\i}}(V_{\i})$};}
\foreach \x in {3.575,7.575}{\node at (\x,-.8) {$\cdot$};\draw[->,thick] (\x-.35,.375)--(\x+.35,.375);}
\end{tikzpicture}
\caption{The guard cancels the common tail in each local ratio. Multiply the resulting left factors in reading order before applying them to the clean product.}
\end{figure}

\begin{theorem}[Arbitrarily spaced edits]\label{th:edit}
Put $c_a=\sum_{s\in\cC}\sigma_s D_{\rm KL}(P^a(s,\cdot)\Vert\sigma)$, in bits. For all $R\ge0$,
\begin{equation}\label{eq:bracket}
 d_{b,a}(bR+c_a)-t\rho_a
      \ \le\ d(R)\ \le\
 d_{b,a}(bR)+t(2a/b+\eta_a)+(t+1)\rho_a .
\end{equation}
The difference between the auxiliary risks is $O_t(c_a^{1/3})$ uniformly over $R\ge0$. Consequently for $a$ of order $\log b$ with a sufficiently large constant, rounded to a multiple of $p$,
\[
              d(R)=d_{b,a}(bR)+O_{M,\phi,t,\law(X_1)}(\log b/b)
\]
uniformly including $R=0$.
\end{theorem}

\begin{proof}
\smallhead{How an edit propagates.}
For each block let $S$ be $e$ times the actual clean prefix product up to its start. If the final $a$ letters of $W$ contain $z$, write $W=LzB$, taking that copy after all allowed marks. Then
\[
 S\phi(uW)=S\phi(uL)e\phi(B)
          =F_u(S,W)\,S\phi(W).
\]
This holds because the common factor $e\phi(B)e$ cancels in~\eqref{eq:local}. Any subsequent clean multiplication preserves the left multiplier. If the incoming state is already $gS$ with $g\in G$, the outgoing multiplier becomes $gF_u$, in that order. Only queried blocks require good guards. The final $a$ letters of the full $b$-block, after $W$, are left free for mixing.

\smallhead{Lower bound.}
Take a word of $m$ full blocks. Set $V_j=(S_j,W_j)$ as above, reading the states from the clean word. The joint process $V_j$ is Markov with transition
\[
 (s,w)\longrightarrow(s',w')\quad\text{with probability}\quad
            P^a(s\phi(w),s')\,\Pp(W=w').
\]
Its stationary law is $\sigma\otimes\law(W)$ since $p$ divides $b-a$. It is irreducible and aperiodic on that support. After the first transition, intermediate full blocks propagate the marginal state by $P^b$, primitive on $\cC$, before a fresh word is drawn. Thus empirical frequencies on every fixed positive-length fraction converge to the design law. Applying the ergodic theorem to log transition probabilities on positive edges gives the typical atom exponent
\[
 h_0=H(W)+\sum_s \sigma_s H(P^a(s,\cdot)).
\]
This holds also from the initial state $e$. The entropy correction of Section~\ref{sec:converse} is exactly $c_a$. By $\ln x\le x-1$ it is at most $4\eta_a^2/(\min_s\sigma_s\ln 2)$.

In addition to the original code store the unedited product $A$ in a constant number of bits. For any requested tuple of blocks apply the corresponding edits in the original word. If the returned product is $A'$, output $(eA'e)(eAe)^{-1}$. When all the queried guards succeed, the propagation identity makes this precisely the ordered group product provided the answer was correct. Guard failure costs at most $t\rho_a$ unconditionally. The distinct-test converse for dependent inputs now applies with the stated entropy correction, followed by Lemma~\ref{lem:ordered}. This proves the first bound.

\smallhead{Upper bound.}
Use a raw prefix of length $b+U$, for $U$ uniform on $\{0,p,2p,\ldots,b-p\}$, followed by $\lfloor n/b\rfloor-2$ full blocks and a raw tail. Store both raw pieces and the clean state $S_{\rm end}$ at the last full block's end. For each fixed mark the probability of landing in the final $2a$ positions of a full block or the final $a$ positions of the prefix is at most $2a/b$. These bad sets are covered by the same residue interval modulo $b$ including the prefix cut. We may fail on such events. If the final $a$ prefix positions contain $z$, we can write the clean prefix as $LzB$ and the edited prefix as $L'zB$. The actual edited prefix product equals $CS_1$, where
\[
                      C=\phi(L')e(e\phi(L)e)^{-1}.
\]
Once we have an estimate $F$ of the ordered group product, return $CF S_{\rm end}$ times the edited raw tail product. The empty tuple uses $F=e$. This returns the whole transition even if multiplication by $e$ on arbitrary elements loses information. Only one prefix guard and at most $t$ local guards must succeed.

We must still justify using an iid coding problem for the dependent $V_j$. Fix the public shift. For any specified increasing list of $r$ block numbers, the joint law of their $V_j$'s is within $r\eta_a$ of the iid law. Before the first such block there are at least $b$ letters from the initial state. Between the end of any queried $W$ and the next queried start there are at least $a$ unobserved letters, a multiple of $p$. Conditional on the earlier queried letters, these fresh multiplications mix the clean state within $\cC$. Each new $W$ is independent of the past. This proves the assertion by successive coupling.

Take a finite repeat-test policy for the iid problem with arbitrarily small slack. Simulate its channels on the actual $V_j$'s as in Section~\ref{sec:sim}, coding each entire cell at once. The empirical input law in each cell converges to the design law as above. For all fixed queried blocks, conditional on any typical full input the joint signals have vanishing discrepancy from the product of the prescribed rows. After averaging over inputs, we can replace the law at just the requested positions by the iid one at additional cost at most $t\eta_a$. Use the iid Bayes decision for the group product. No conditioning on guard success, message quality or observed word values enters this comparison. Average over shifts and take slacks down to zero. The raw pieces have bounded length for fixed $a,b$. This proves the upper bound.

\smallhead{The gap in rates.}
Write $s=bR$, $c=c_a$. If $c=0$ there is no gap. Otherwise erase each signal in a repeat policy at rate $s+c$ independently with probability $c/(s+c)$, returning the prior on erasure. This scales the information to $s$ and affects a request with probability at most $tc/(s+c)$. Apply with arbitrary slack and pass to a limit. This suffices if $s+c\ge c^{2/3}$.

For smaller $s+c$ use the distinct test at $L=t$. For each task of arity $r$, take the first $r$ cells. Their total information is at most $t(s+c)$ on every realized list. The expected relative entropy of their product posterior against the product prior equals this sum of individual informations. By Pinsker and Jensen, the improvement over the no-information Bayes decision for this task is at most $\sqrt{t(s+c)\ln(2)/2}$. Apply this to a task of largest prior risk. Ignoring the source is feasible at zero rate, so the gap is $O_t(c^{1/3})$ here as well.
\end{proof}

\smallhead{What is finite.}
The number of auxiliary tasks grows with $b$. The result bounds a limit by finite decision problems with controlled additive error at every positive rate. Storage of the fixed transition table and search over signal policies can be prohibitive. The proof uses both finite state and independence of the letters. The generalization to a learned machine with a continuous state is open.

\section{What the first omitted action conceals}\label{sec:cursor}
The preceding result outputs an entire transition. Here only a terminal state is scored. This distinction produces a second memory threshold. Write permutations in function order, with the rightmost applied first. Let $k\ge2$. The starting state $A$ is uniform on $[k]$. Actions $X_j$ are independently uniform on the symmetric group $S_k$ and independent of $A$. The encoder sees the start and all actions. The reader has no separate copy of the start, the action sequence or the removed symbols.

Let $Y=X_n\cdots X_1(A)$, $H_j=X_n\cdots X_{j+1}$ and
\[
 D_j=H_jX_j^{-1}H_j^{-1},\qquad B_j=D_j(Y).
\]
Cancelling the suffix shows that $B_j$ is the answer to omitting $j$. The answer for $i<j$ is $D_j(B_i)$. More generally, apply the $D$'s in increasing order of omitted addresses. At each step the suffix of the next omitted token is unaffected by earlier omissions. The transformation from $(X_j)$ to $(D_j)$ is a bijection by recovery from right to left. Thus the $D_j$ are independent uniform permutations, independent also of $Y$ because the start is uniform. In particular, conditional on $Y$, all $B_j$ are iid uniform on $[k]$.

This also identifies the finite ordered tasks for any fixed number of omissions. Relabel $Y$ to a fixed first state by a permutation depending only on $Y$ and conjugate every $D_j$ by it. The relabeled actions are again iid uniform and independent of $Y$. Store $Y$ at constant cost and apply Theorem~\ref{th:main} to products acting on that fixed first state. Conversely one can independently sample $Y$, undo the relabeling, recover the original inputs and simulate any original code. This is equality of the achievable regions.

\smallhead{How informative are the single answers?}
Given $Y,B_1,\ldots,B_n$, $D_j$ is uniform among the permutations mapping $Y$ to $B_j$. When $B_i=Y$ the pair answer is known. Otherwise it is uniform on $[k]\setminus\{B_j\}$. Optimal success for every fixed pair is
\[
              \frac1k+\frac{k-1}{k}\frac1{k-1}=\frac2k.
\]
More clean examples cannot improve this number for a representation consisting of precisely these answers, even if the reader already knows the exact transition law.

\subsection{The exact price of improving the second answer}
Write $m=k-1$. For a permutation $\tau$ let $d_m(\tau)$ be its fraction of nonfixed points. Define
\[
 Z_m(\lambda)=\sum_{\tau\in S_m}2^{-\lambda d_m(\tau)},\qquad
 C_m(d)=\sup_{\lambda\ge0}\{\logb(m!)-\logb Z_m(\lambda)-\lambda d\}.
\]
This is zero for $d\ge 1-1/m$, and $\logb(m!)$ at zero. Set $C_1(d)=0$.

\begin{theorem}[Residual information]\label{th:cursor}
Require vanishing maximum fixed-address error on clean and single-omission answers. For maximum fixed-pair error with limiting upper bound $D$, the optimal rate in bits per action is
\[
                \logb k+C_{k-1}\!\left(\frac{kD}{k-1}\right).
\]
Consequently single answers alone cost $\logb k$, and reliable pairs cost $\logb(k!)$. Keeping all actions then suffices for every number of omissions.
\end{theorem}

\begin{proof}
Given $Y,B^n$, order the remaining $m$ inputs and outputs of each $D_j$ canonically. The remaining maps $T_j$ are independent uniform permutations in $S_m$, independent of $Y,B^n$ in these coordinates. We first check the relevant distortion problem, including reconstructions that need not be permutations.

For any map $v:[m]\to[m]$, let $d(\tau,v)$ be fractional Hamming distance. Then
\[
              \sum_{\tau\in S_m}2^{-\lambda d(\tau,v)}
                    \le Z_m(\lambda).
\]
Indeed after removing $2^{-\lambda}$ expand the product of
$1+(2^{\lambda/m}-1)\ind\{\tau(i)=v(i)\}$. A set of $s$ required matches admits $(m-s)!$ permutations if the prescribed outputs are distinct and none otherwise. A bijection maximizes every coefficient. Thus the relative entropy inequality gives
\begin{equation}\label{eq:residual}
 H(T\mid V)\le\logb Z_m(\lambda)+\lambda\,\E d(T,\widehat v(V))
\end{equation}
for arbitrary observations $V$ and predictions $\widehat v$. This calculation permits a reader that guesses the images independently.

\smallhead{Converse.}
Expose public and decoder coins and provide $Y$ for free. Let $U$ collect message and coins. By Fano and the single-answer guarantee, $H(B^n\mid U,Y)=o(n)$. Hence at least $n\logb k-o(n)$ bits of the available information have gone to $B^n$. Now give $B^n$ to the decoder. For each $j$, choose a map of posterior most likely images for $T_j$ from $V=(U,Y,B^n)$. On the event $B_i\ne Y$, the correct residual input is the rank of $B_i$ among the $m$ remaining inputs. For every $i<j$ the posterior mode can do at least as well as the original prediction on this event, counting the known case $B_i=Y$ as error zero.

Average uniformly over $j=2,\ldots,n$, then over $i<j$. For each $j$ the empirical distribution of the preceding $B_i$ has expected total variation from uniform $O_k((j-1)^{-1/2})$. Even though the error map depends on those values, its entries lie in $[0,1]$, so the same discrepancy bound applies pathwise before taking expectations. The uniform image error averaged over $j$ therefore satisfies
\[
       \frac{m}{k}\,\frac1n\sum_{j=1}^n \E d(T_j,\widehat v_j)
                  \le D+o(1).
\]
Use~\eqref{eq:residual}, conditional entropy subadditivity and independence to bound $I(T^n;U\mid Y,B^n)$ from below. Add $I(B^n;U\mid Y)$ by the chain rule, divide by $n$, and take the supremum over fixed $\lambda$. Public coins independent of the inputs contribute no initial information.

\smallhead{Achievability.}
Send $Y$ and all $B_j$ exactly. For each residual permutation take a reproduction with conditional probability proportional to $2^{-\lambda d(T,\widehat T)}$ on permutations. The reproduction is uniform by symmetry and the mean distortion $d$ is the same at every input coordinate. Conditional entropy equals $\logb Z_m(\lambda)+\lambda d$. The mean distortion decreases continuously from $1-1/m$ to zero for $m>1$, with the latter attained in the limit. Thus the mutual information equals $C_m(d)$ by~\eqref{eq:residual} and equality for this channel. Simulate the channel on $T^n$ using Section~\ref{sec:sim}, independently of the $B$'s and $Y$. A pair needs a residual image with probability $m/k$, giving the promised error for every pair. Use raw residual permutations at zero distortion and a fixed zero-information rule above the zero-rate threshold.
\end{proof}

\subsection{A different frontier when the metric averages pairs}
For $k=3$ the residual permutation is a fair bit. Write $r=R-\logb3\in[0,1]$ for the extra rate. From Theorem~\ref{th:cursor}, optimal maximum pair error with reliable singles is
\begin{equation}\label{eq:worstbits}
               \tfrac23\bent^{-1}(1-r),
\end{equation}
using the inverse on $[0,1/2]$. In contrast, if the evaluation picks an unordered pair uniformly, later addresses are more likely to supply the second action.

\begin{proposition}\label{pr:weighted}
With uniform pairs in place of the maximum over pairs, the optimal mean pair error for $k=3$ is
\[
  \frac23\int_0^1 2u\,d_\beta(u)\,du,\qquad
  d_\beta(u)=\frac1{1+2^{2\beta u}},\qquad
  \int_0^1[1-\bent(d_\beta(u))]\,du=r .
\]
Here $\beta\ge0$, with endpoints understood by limits. This error is strictly below~\eqref{eq:worstbits} for $0<r<1$.
\end{proposition}
\begin{proof}
Use the converse of Theorem~\ref{th:cursor}. Let $d_j\le1/2$ be the unconditional error of the posterior mode of the residual bit at $j$ after providing all singles. Subadditivity and binary Fano give $n^{-1}\sum_j(1-\bent(d_j))\le r+o(1)$. At a fixed $j$, all earlier addresses with $B_i\ne Y$ ask for this same bit, up to a known relabeling. Average over $j$ with weights $2(j-1)/(n(n-1))$. The empirical discrepancy term again tends to zero. Hence the pair error is bounded below by
\[
             \frac23\frac1n\sum_{j=1}^n
                 \frac{2(j-1)}{n-1}d_j-o(1).
\]
For every $\beta>0$ the unique pointwise minimizer of $1-\bent(d)+2\beta u d$ on $[0,1/2]$ is $d_\beta(u)$. Apply this inequality at $u=(j-1)/(n-1)$ and pass to Riemann integrals. The constraint is continuous and strictly increasing in $\beta$ between its endpoints. At an interior rate a constant distortion cannot minimize the integral by strict convexity and variation with $u$. Conversely code consecutive subintervals of residual bits separately by the corresponding binary symmetric channels, using a fine step approximation and the construction of Section~\ref{sec:sim}. Take limits. This is weighted binary rate distortion. The weight comes from the earlier states that can be reached, even if the representation was chosen jointly from the entire story.
\end{proof}

At $r=1/4$, optimal limiting success is $85.70\%$ for maximum pair error and $88.10\%$ for average pair error. The second number is a numerical integral. A code can beat the first number in mean accuracy by sacrificing particular addresses. There is no contradiction.

\section{A learned recurrence, tested after compression}\label{sec:exp}
For $S_3$ choose a random bijection from six anonymous tokens to the six permutations separately for each seed. Supply only the start, two intact tokens and the terminal cursor as training data. Neither edited examples nor action tables nor intermediate states are supplied.

\smallhead{Identification.}
All two-step observations at all starts identify the actions in this model class. If another assignment satisfies $Z_bZ_a=X_bX_a$ for all ordered token pairs, then $Z_b^{-1}X_b=Z_aX_a^{-1}=L$ is common and $LX_bL=X_b$. One true token acts as identity, so $L^2=1$. Thus $L$ commutes with $S_3$ and equals identity. For $S_2$ a common flip preserves every two-step label but changes one-step labels. Length extrapolation depends on which ambiguities survive the training interface.

\smallhead{Fit.}
Use a tied recurrence with six stochastic $3\times3$ transition matrices given by row softmax of 54 logits. From one-hot starts minimize terminal negative log likelihood. Each run uses 160 full-batch Adam steps, learning rate $.12$, coefficients $.9,.999$, numerical offset $10^{-8}$, and iid centered Gaussian initial logits of standard deviation $.6$. Project each learned matrix to a permutation of maximum summed selected probability. No bijection is enforced between tokens and learned permutations. Choose the best of eight initializations by training error after projection, breaking ties by soft loss and then index. Controls are a single start and exact empirical risk minimization over all $6^6$ assignments with lexicographic tie breaking. Six deployed actions cost 16 shared bits under radix packing.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Training words &8&16&32&64&128&512&4096\\
\midrule
One start &0&0&1&2&3&2&2\\
Eight starts &0&2&5&5&5&5&5\\
Exhaustive fit &1&4&5&5&5&5&5\\
\bottomrule
\end{tabular}
\end{center}
Entries count exact recoveries of the entire hidden table over five seeds, with nested training samples. The five successes at size 32 for the restarted learner could have suggested reliable recovery. A post hoc check on 100 further seeds at size 32 found \textbf{20, 81 and 99} recoveries respectively. There were 97 unique empirical minimizers. An independently vectorized fit reproduced the original assignments at this size. Identification and optimization are separate issues.

\subsection{What the stored bits buy}
For the storage test use the five restarted fits at 4096 examples, all exact. Each receives 256 independent fresh stories per length at lengths 32, 128 and 512. This is conditional performance after successful recovery. The transition is learned. The choice of group, projection and coding procedures are supplied.

For $S_3$, $D_j$ is determined by $Y,B_j$ and its sign, which equals the sign of $X_j$. One can obtain the required digits in one pass with a final relabeling. Maintain $P_j=X_j\cdots X_1$. Record $P_j^{-1}P_{j-1}(A)$ and the sign of $X_j$. At the end apply $P_n$ to each recorded cursor to get $B_j$. The input can now be discarded. In our tests the final state is byte-serialized and decoded. Temporary arrays, numerical training parameters and shared tables are separate. At length 512, $\lceil513\logb 3\rceil=814$ bits hold the clean and single answers. The full 1326-bit representation has exactly the cost of radix packing the initial cursor and all 512 actions.

\begin{table}[tb]
\centering\small
\caption{Mean pair accuracy in percent on length 512. The action subset uses the same total bit budget but sacrifices single accuracy. All other columns retain clean and single answers exactly.}\label{tab:comp}
\medskip
\begin{tabular}{@{}rrcrrr@{}}
\toprule
Bits & Bytes & Action subset (single / pair) & Sign subset & Majority & Book\\
\midrule
814 &102&74.27 / 58.41&66.70&--&--\\
830 &104&75.04 / 59.37&67.84&71.34&69.87\\
878 &110&77.50 / 62.54&71.07&75.76&76.98\\
942 &118&80.61 / 66.83&75.17&79.14&82.99\\
1006&126&83.87 / 71.61&79.15&83.32&87.31\\
1326&166&100 / 100&100&--&--\\
\bottomrule
\end{tabular}
\end{table}

For each 32-sign block, $b$ bits can retain $b$ chosen signs, encode $b$ nearly equal pieces by majority, or select the nearest of $2^b$ independent uniform 32-bit words by Hamming distance. The sign subset is drawn globally at the equivalent total cost. Unknown signs are treated as even. The action subset keeps the clean state and as many whole $D_j$'s as fit at publicly chosen positions and substitutes identity elsewhere. Raw replay is exact. The book costs $32\cdot2^b$ shared bits per seed and length. With one extra bit per block, majority beats this random book. With eight, the book gives $82.99\%$ with sample standard deviation $.0107$ percentage points across seeds. The corresponding means at lengths 32 and 128 are $83.29\%$ and $82.95\%$.

For a fresh uniform book define $v_i=2^{-32}\sum_{j=0}^i\binom{32}j$. The expected fractional sign error equals $\sum_{i=0}^{31}(1-v_i)^{2^b}/32$ by summing the tails of the minimum distance. At $b=8$ the resulting pair accuracy is $82.9889\%$. The measured value is close to this finite prediction. None of the smaller representations in Table~\ref{tab:comp} answered every pair on even one of the 1280 length-512 test stories. We counted all 167,444,480 pair answers per method by accumulating the joint counts of earlier true and predicted single states. These are heavily dependent measurements. An independent direct check covered 814,356 omission subsets over all words and starts at lengths 1 through 5, including the empty subset.

\subsection{A stronger control and the danger of optimizing the mean}
After the initial runs we compared two encoders with the same 128 extra bits and 8192 shared table bits. A fresh random book uses 256 words of 32 bits. A trellis uses 1024 states with two outgoing edges and a random four-bit label on each edge. Start at zero, update state $s$ by $s\gets(2s+b)\bmod1024$ for path bit $b$, and concatenate edge labels. Dynamic programming finds a path of 128 bits minimizing the chosen cost with a free terminal state. Trellis quantization is established technology, including in model compression~\cite{qtip}. Both methods use the same public random permutation of positions per seed. The encoder uses either ordinary sign Hamming error or the exact pair loss
\[
            \sum_j \ind\{\widehat{\rm sign}_j\ne{\rm sign}_j\}
                          \sum_{i<j}\ind\{B_i\ne Y\}.
\]
Indeed the two orientations agree on $Y$ and disagree on every other input. The weights are computed from stored single answers, so neither procedure observes future requests. We scored all pairs on the same five held-out sets as before.

\begin{center}
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Encoder & Cost & All pairs & Equal later & Early & Late\\
\midrule
Book & Sign &82.97&82.98&82.98&82.91\\
Book & Pair &85.34&81.00&70.59&90.08\\
Trellis & Sign &84.49&84.52&84.61&84.45\\
Trellis & Pair &86.89&82.36&71.20&91.60\\
\bottomrule
\end{tabular}
\end{center}

Percentages use all pairs uniformly in the first column of results. The next chooses the later address $j$ uniformly from 2 through 512, then the earlier one uniformly below $j$. Early and late restrict that second scheme to $j=2,\ldots,128$ and $385,\ldots,512$. The two trellises have across-seed standard deviations of $.108$ and $.075$ percentage points on the all-pairs metric. The four results use the same stories, and this is a post hoc comparison. The mean advantage from the pair cost conceals large losses at early addresses. In particular $86.89\%$ exceeds the asymptotic $85.70\%$ for the fixed-address criterion in a different metric.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.100cm,y=0.135cm,font=\footnotesize]
\foreach \y in {70,75,80,85,90}{
 \draw[graytext!24] (0,\y)--(100,\y);
 \node[left,text=graytext] at (0,\y){\y\%};
}
\foreach \x/\lo/\hi/\name in {18/84.61/71.20/Early,50/84.49/86.89/All pairs,82/84.45/91.60/Late}{
 \draw[graytext!65,line width=1.1pt] (\x,\lo)--(\x,\hi);
 \fill[navy] (\x,\lo) circle (2.5pt);
 \fill[clay] (\x-.93,\hi-.69) rectangle (\x+.93,\hi+.69);
 \node[anchor=west,text=navy] at (\x+1,\lo){\lo};
 \node[anchor=east,text=clay] at (\x-1,\hi){\hi};
 \node[below] at (\x,69){\name};
}
\fill[navy] (15,97) circle (2.5pt);
\node[anchor=west,text=navy] at (17,97){Sign error};
\fill[clay] (55,96.31) rectangle (56.86,97.69);
\node[anchor=west,text=clay] at (58,97){Pair error};
\end{tikzpicture}
\caption{Same learned cursor, trellis, code length and test set. Changing only the criterion used to choose the path raises average pair accuracy by 2.40 percentage points but lowers accuracy on early addresses by 13.41 points. Points are mean accuracies.}\label{fig:metric}
\end{figure}

\section{When order changes an ordinary zero-one loss}\label{sec:affine}
Consider \(h_i=a_i h_{i-1}+b_i\) over \(\mathbb F_3\), starting at the known state \(h_0=0\), with iid tokens uniform on \(\mathbb F_3^\times\times\mathbb F_3\). This is the full permutation group \(S_3\) acting on three states. A request omits any fixed set of at most two different original addresses. Its loss is ordinary zero-one error on the revised terminal state. No singleton constraint is imposed. In this section exchangeability means exactly the raw-word posterior-in-law condition of Proposition~\ref{pr:order}. In particular \textbf{all} available memory and public coins enter the posterior. The encoder has fixed maximum length \(nR+o(n)\) bits. Queries are chosen independently of the source and coins.

\textbf{Theorem A.} For every \(0\le R<\log_2 6\), every exchangeable representation has limiting best terminal success exactly \(1/3\) for each fixed request, uniformly over the possible addresses. At \(R=\log_2 6\) it can be perfect. Without the exchangeability constraint, for every \(0<R\le\log_2 6\) the limiting worst-request success is at least \[
 \frac13+\frac23 z_6(R)^2 >\frac13 ,
\] where \(z_g(R)\) is defined below. The same conclusions hold with 3 replaced by \(k\ge3\) and 6 by \(k!\) for uniform permutations on \(k\) states. More generally they hold with \(k\) states and group size \(g\) for any nontrivial finite centerless group acting faithfully with every nonidentity normal subgroup transitive.

The distinction concerns the order used by the encoder. The achieving construction uses a common channel at every position after a change of variables involving the order (Figure~\ref{fig:affine}). The raw exchangeability condition is stringent. Even storing the exact clean terminal state in a few extra bits can break it. Giving such a summary outside the exchangeability test, or asking for exchangeability of already transformed tokens, changes the problem. No conclusion about all KV caches, nonuniform sources or learned language tasks follows.
\subsection{Conditional replicas in a common random order}
Let \(G\) denote the token group, \(g=|G|\), and fix any omitted set of bounded cardinality. Let \(U\) be the message and all public randomness. We can also append the product in any fixed abelian quotient of the retained tokens as a constant-size extra message when needed. Such a product is invariant under permutations fixing the omissions. Revealing it preserves exchangeability of the posterior under these permutations. This follows by conditioning each random probability measure on the quotient value drawn from its induced distribution.

Take two conditionally independent words \(X,X'\) from the posterior given \(U\). Their joint \textbf{unconditional} law is invariant under a common permutation of the retained positions. Indeed it is the expectation of the tensor square of the random posterior measure. It suffices to bound the probability that their terminal outputs coincide after uniformly permuting the retained paired letters in the same way.

\textbf{Diversity of paired letters.} Let \(m=n-O(1)\) be the number of retained sites. For any fixed \(R<\log_2 g\), choose a small \(\epsilon>0\) with \[
 R+h_2(\epsilon)+\epsilon\log_2(g-1)<\log_2 g .
\] Except with exponentially small probability, the retained first word differs on more than \(\epsilon m\) positions from \textbf{every} coordinatewise function of the retained second word. To see this, fix a function \(f:G\to G\). The proposed reconstruction from \(U\) is to draw a posterior word independently and apply \(f\) at each retained site. Conditional on the public coins, every randomized reconstruction using at most \(2^{nR+o(n)}\) possible messages has success probability within the Hamming ball of radius \(\epsilon m\) bounded by \[
 2^{nR+o(n)} g^{-m}\sum_{l\le\epsilon m}\binom ml(g-1)^l .
\] This follows by dropping the message probability for each ball and using the uniform prior on the retained word. Take a union bound over the constant \(g^g\) functions. Also every symbol of the first word occurs at least \(m/(2g)\) times except with exponentially small probability by its marginal law.

For such a pair, in each column of the joint frequency table select a most frequent first letter given that second letter. The total mass off these choices exceeds \(\epsilon\). Thus two distinct first letters \(a,c\) paired with the same second letter \(x\) each occur at least \(\epsilon m/g^2\) times. Each additional prescribed first letter has at least one second partner with multiplicity at least \(m/(2g^2)\).

\textbf{Swapping a short word.} Use product order for the following group calculation. Reversing the reading order on all retained sites leaves a uniform permutation uniform. Since the center is trivial, some \(b\in G\) satisfies \(abc\ne cba\). Otherwise \(c^{-1}a\, b=b\,a c^{-1}\) for all \(b\), forcing \(c^{-1}a=a c^{-1}\) central by taking \(b=1\). Set \(d=(cba)(abc)^{-1}\ne1\). Then \(d\in [G,G]\). For every \(h\in G\), a five-letter block \[
             (h,\ a,\ b,\ c,\ (abc)^{-1}h^{-1})
\] has product 1 and swapping its second and fourth letters gives \(h d h^{-1}\). The corresponding second-word product is unchanged because those two paired letters have the same second entry \(x\). Choose frequent second partners for every padding and middle letter as above.

Let \(N\) be the normal subgroup generated by \(d\), a nontrivial subgroup of \([G,G]\). List these five-letter blocks once per \(h\) and repeat the list \(g\) times. Independent fair swaps within those blocks produce a first product whose distribution has support \textbf{all} of \(N\), while leaving the second product fixed. Indeed positive words in the conjugates generate \(N\) by finiteness. A shortest such word needs fewer than \(g\) factors by distinct partial products. Each factor can be placed in its own repetition, with all other choices set to identity. Thus the distribution has a fixed positive uniform component on \(N\).

\textbf{Why this works under sampling without replacement.} In the common permutation expose disjoint consecutive blocks of the fixed length just described. For each, reveal it fully unless it matches the prescribed paired pattern up to the designated swaps. On matching, hide exactly the orientations. Every orientation then has identical multiplicities. Conditional on the exposed data, the hidden swaps are independent and fair across and within matches. During the first \(c m\) blocks, for small constant \(c>0\) depending on \(g,\epsilon\), every needed paired type still has linear multiplicity irrespective of previously exposed data. The probability of an exact prescribed ordered block is therefore bounded below by a positive constant. The probability of a match is at least that large. If \(L\) matches occur and the uniform component has mass \(\alpha>0\), the probability no uniform component is used is \(E(1-\alpha)^L\), exponentially small by successive conditioning. This argument uses only constants for a fixed group. They can be extremely small.

On using a uniform component, condition on the other factors. The second product is fixed. The first product is uniform on a coset of \(N\). Its action on the given start is uniform on the state space by transitivity of \(N\). Thus the two terminal states coincide with probability at most \(1/k+o(1)\), uniformly in the omitted set. If \(p_U\) is the conditional terminal law, that collision probability is \(E\|p_U\|_2^2\). Hence \[
 E\|p_U-\mathbf1/k\|_2^2=o(1).
\] Even an optimal decoder has success at most \(1/k+o(1)\), and uniform guessing attains \(1/k\).

For \(S_k\), a permutation commuting with every transposition is the identity when \(k\ge3\). Any normal subgroup has an orbit partition invariant under every permutation, which is either the discrete or one-cell partition by double transitivity. A nonidentity subgroup cannot have all orbits singleton. This verifies the hypotheses including \(k=4\). The same argument applies to the full invertible affine group in one dimension over any finite field of size at least three. Translations and nontrivial scalings give trivial center, and the action is doubly transitive.
\subsection{An exact product curve for two omissions}
For this calculation we switch from reading order to function composition, with the rightmost action applied first.
Here the score is zero-one accuracy of the entire revised product. Let \(G\) be \textbf{any} finite group, \(g=|G|\ge2\). For \(0\le z\le1\) set \[
 p_z=z\delta_e+(1-z)\mathbf1/g,\qquad
 r_g(z)=\log_2 g-H(p_z),\qquad z_g(R)=r_g^{-1}(\min\{R,\log_2 g\}).
\] The function \(r_g\) is increasing and convex, and its inverse is concave. This uses entropy concavity and strict decrease along the segment from uniform to a vertex.

\textbf{Theorem B.} For iid uniform tokens, arbitrary spacing of at most two omissions and no singleton requirement, the unrestricted limiting optimal worst-request success is \[
 \boxed{\quad \frac1g+\left(1-\frac1g\right)z_g(R)^2 . \quad}
\] It also equals the optimum when only two-omission requests are scored. In an abelian group the formula includes arbitrary specified overwrites as queries, by multiplying back the known replacements. For a nonabelian group it applies to omissions, or to any one fixed replacement token at all sites as explained below. Arbitrary choices of different replacement values are separate.

Write the original product \(Y=X_n\cdots X_1\), \(H_j=X_n\cdots X_{j+1}\), \(D_j=H_j X_j^{-1}H_j^{-1}\). Then the edited product at \(i<j\) is \(D_jD_iY\), and one omission gives \(D_iY\). Right-to-left reconstruction makes \((X_j)\mapsto(D_j)\) a bijection, so the new letters are iid uniform. Also \(D_n\cdots D_1Y=e\), by omitting the entire word. Storing \(Y\) costs \(O(1)\) bits. A decoder for the original product immediately gives a decoder for \(D_jD_i\) by multiplying its answer by \(Y^{-1}\) when this extra information is retained. Conversely the ordered product decoder and \(Y\) suffice.

By Theorem~\ref{th:main} it is enough for a converse to bound the success of a repeat-test policy on iid \(D\)'s. For posteriors \(p,q\), the probability of any specified two-letter product under independent draws is an inner product of \(p\) with a permutation of \(q\). Subtracting the uniform vector \(u\) bounds that probability by \[
      1/g+\|p-u\|_2\|q-u\|_2 .
\] The sharp Shannon entropy versus Euclidean norm theorem of Sakai and Iwata~\cite{entropyextreme} gives \[
 \|p-u\|_2\le\sqrt{1-1/g}\ z_g(\log_2 g-H(p)).
\] At a fixed entropy the one-large-coordinate distribution maximizes the Euclidean norm, and centering subtracts the same \(1/g\) from its square. Average over the posterior laws separately and use Jensen's inequality. Next sample two cells independently uniformly, sort them, and apply the repeat test, including repeats. The upper bound on success is symmetric in their two expected norms. Its average conditional on the realized list is \(1/g\) plus the squared mean expected norm. By concavity again, this mean is at most \(\sqrt{1-1/g}\,z_g(R)\) under the per-list rate constraint. Take the vanishing slacks to zero.

For achievability use a common channel whose posterior is \(z\delta_{\widehat D}+(1-z)u\) with \(\widehat D\) uniform and \(z=z_g(R)\). Its information cost is \(R\) up to saturation. Conditional on the signals the product equals the product of the two distinguished points with a mixture weight \(z^2\), and otherwise has the uniform law. The single-omission success has \(z\) instead of \(z^2\), hence is at least as large. This proves the formula by Theorem~\ref{th:main}. A single fixed replacement \(a\in G\) changes the letter transform to \(D_j=H_j a X_j^{-1}H_j^{-1}\), again a bijection and with the same cancellation rule. The family must specify that same \(a\) for all requests.

For a fixed initial point and a transitive action, the common channel lower bound in Theorem A follows from the same signaling scheme. Under the ideal product signal law, \(Y=(D_n\cdots D_1)^{-1}\) is independent of any one or two \(D\)'s and their local signals when \(n>2\), because at least one remaining independent factor is uniform. The uniform component acts uniformly on the state. The conditional-on-word type simulation of Section~\ref{sec:sim} approximates the joint law of the word and the requested signals in total variation uniformly in the request, even when the code also stores \(Y\). This justifies the bound with \(1/k\) in place of \(1/g\). Exact unrestricted terminal accuracy at intermediate rates is a separate question.
\subsection{The full product under exchangeability}
For \(G=S_3\), every nontrivial subgroup of the derived group \(A_3\) is \(A_3\). The proof of Theorem A with the retained sign revealed gives a posterior on the corresponding three-element sign class converging to uniform in expected total variation. This conclusion is uniform over the omitted set. Prior to revealing the sign, optimal full-product success consequently equals one third the optimal retained-sign success, up to \(o(1)\). Indeed replacing both conditional sign-class laws by uniform changes the posterior by the sign-probability-weighted sum of their total variation errors.

The optimal worst-request retained-sign accuracy at rate \(R\) is \((1+z_2(R)^2)/2\) by Theorem B for two signs. The sign-only converse applies because iid conditional permutations can be simulated from iid signs with independent encoder randomness. For achievability, simulate a common binary symmetric channel using a uniform public permutation of the coordinates and store also the total sign. The random permutation makes the raw posterior law exchangeable. The total sign is itself permutation invariant. For the full-product answer guess uniformly in the predicted sign class. Therefore the exact exchangeable curve for \(0\le R<\log_2 6\) is \[
 \boxed{\quad (1+z_2(R)^2)/6 .\quad}
\] At \(R=\log_2 6\) raw storage gives 1. This discontinuity is specific to the exchangeability restriction. For \(k=4\) the nontrivial normal Klein subgroup is smaller than \(A_4\), so this last sign-only argument cannot simply be copied.
\subsection{The actual bit deficit near lossless storage}
Let \(G\) be a nontrivial finite centerless group of order \(g\), acting faithfully on \(k\ge2\) states with every nonidentity normal subgroup transitive. For iid uniform letters of \(G\), set \(b_n\) the \textbf{actual available} fixed-width memory budget in bits, with \(0\le b_n\le n\log_2 g\). Write \(r_n=n\log_2g-b_n\) for the number of bits saved relative to lossless indexing. The optimal worst fixed-query terminal accuracy among exchangeable memories tends to \(1/k\) \textbf{if and only if} \[
                          r_n/\log n\longrightarrow\infty .
\] In particular saving any fixed positive fraction of the word is unnecessary for collapse. Saving a diverging multiple of \(\log n\) bits suffices. In contrast, if \(r_n\le C\log_2 n\), the optimum stays bounded above random guessing by a positive amount depending on \(C,G\). This is a threshold for convergence to chance, not an exact curve inside the logarithmic window.
\smallhead{Converse.}
Use the two posterior replicas \(X,X'\) from the proof of Theorem A. Fix \(O(1)\) omissions, retaining \(m=n-O(1)\) sites. The pair of retained words is invariant in law under uniform common permutation. If \(r_n/\log n\to\infty\), then \[
 s=\min_{f:G\to G}\#\{j:X_j\ne f(X'_j)\}
\] on retained sites tends to infinity in probability, uniformly in the omissions. For each fixed \(K\), a union bound over \(g^g\) maps and the Hamming volume estimate give \[
 \Pr(s\le K)\le g^g\,2^{b_n} g^{-m}
        \sum_{i\le K}\binom mi(g-1)^i=o(1).
\] Both replicas marginally have each retained letter at least \(m/(2g)\) times with probability \(1-o(1)\).

Condition on this good multiset of paired letters. In each column of the joint frequency table, a modal first letter has count at least \(m/(2g^2)\) because the second replica has typical counts. Some off-mode pair \((c,x)\) has multiplicity \(u\ge s/g^2\). Let the modal pair in that column be \((a,x)\). Every further prescribed first letter has some partner of multiplicity at least \(m/(2g^2)\). Choose \(b\) so that \(d=(cba)(abc)^{-1}\ne1\), as in Theorem A. Let \(N\) be its normal closure.

The following modification avoids requiring many rare pairs in one consecutive block. Scan at most \(T=\lfloor c_0 m\rfloor\) disjoint consecutive blocks of \textbf{five} paired letters in product order, for small enough \(c_0=c_0(g)>0\). Maintain a baseline product \(P\) of all earlier first-word blocks. The next desired multiplier is \(h d h^{-1}\), where the list of targets cycles through all \(h\in G\), advancing only on a match. Put \(H=P^{-1}h\). Look for the first-word block \[
          (H,\ a,\ b,\ c,\ (abc)^{-1} H^{-1})
\] with the designated partners, or its swap at positions 2 and 4. On a match conceal the orientation and define the baseline to be the unswapped block. Otherwise disclose both ordered blocks in full. This rule uses only exposed data. Each matched block's baseline first product is identity, and its hidden alternative is \(H d H^{-1}\). Its second product is independent of the hidden orientation. Counts of used paired types are known in either case.

Conditional on the resulting transcript, all hidden orientations are independent fair signs. Indeed every orientation gives the same consumed paired multiset and all future decisions are functions of the disclosed data. Factor the full first product as the ordered product of the perturbations times the full baseline. A perturbation equals either identity or \(P(H d H^{-1})P^{-1}=h d h^{-1}\), since moving baseline prefixes to the right conjugates each new multiplier by the \textbf{baseline} prefix. Thus the realized perturbations occur in the desired order regardless of hidden earlier choices.

Take \(5c_0<1/(8g^2)\). All chosen abundant types remain abundant deterministically. The single rare type \((c,x)\) is needed once explicitly. If a padding type coincides with it, it too was abundant from the start. With probability \(1-O(1/u)\), fewer than half of its \(u\) copies lie in the first \(5T\) positions, by the hypergeometric mean and variance. At every step until half are consumed, the conditional probability of the requested ordered block is at least \(c_1 u/m\) by successive draws without replacement. Hence the number of matches diverges in probability as \(s\to\infty\). For an explicit justification, replace trials after premature depletion by independent Bernoulli trials at this lower probability. The modified count stochastically dominates a binomial of mean \(\Omega(u)\), by uniform-random-variable coupling at each step. Returning to the original count costs only \(O(1/u)\) in probability. This avoids conditioning the sampling law on future nondepletion.

Every consecutive group of \(g\) complete cycles in the target list has support all of \(N\). Positive words of length less than \(g\) in the conjugates suffice by taking shortest words in the finite group, and one can place one factor per cycle. This yields a fixed positive uniform component. The independent orientation products consequently converge in total variation to uniform on \(N\), conditional on transcripts with growing match count. The second product is fixed. Transitivity implies that the collision probability of the terminal states is \(1/k+o(1)\). By the same posterior \(L^2\) argument as Theorem A, this bounds expected accuracy by \(1/k+o(1)\), uniformly over requests.
\smallhead{Construction.}
Suppose \(r_n\le C\log_2 n\), possibly along a subsequence. Take any fixed \textbf{even} integer \(j>C\). A public independent book of \(2^{b_n}\) uniform words is scanned for the first center at exactly Hamming distance \(j\) from the input, falling back to its first center on failure. The mean number of matches is \[
                  2^{-r_n}\binom nj(g-1)^j\longrightarrow\infty .
\] Failure probability is \(o(1)\). The random posterior measure given book and index is exchangeable in law because the book distribution is invariant under coordinate permutations, and the encoding and tie rule are equivariant. The decoder simply returns the retained center's terminal state.

Conditional on any input and a successful search, the mismatch set is a uniform \(j\)-subset. The probability that it meets a fixed bounded omission set is \(O(j/n)\). At each mismatch the relative group element is independently uniform on \(G\setminus\{e\}\). Factoring the center's retained product into its deviations times the input's retained product conjugates each deviation by a fixed input prefix, preserving this law. Write \(u_G\) for uniform measure on \(G\). The deviation law is \(u_G-(\delta_e-u_G)/(g-1)\), and its \(j\)-fold convolution is \[
 u_G+(g-1)^{-j}(\delta_e-u_G)
\] because \(j\) is even and \(u_G\) absorbs every probability. Therefore the limiting success is at least \[
               1/k+(1-1/k)(g-1)^{-j}>1/k .
\] For \(S_3\), one may use only mismatches by a nonidentity element of \(A_3\). This is conjugation invariant and transitive on the three states, so replacing \(g-1\) by 2 improves the displayed margin. The mean count then uses \(2^j\) in place of \((g-1)^j\), still diverging.

If \(r_n/\log n\) fails to tend to infinity, a bounded subsequence of that ratio exists and the lower construction on it prevents convergence to chance. The fixed-width qualification matters. An unspecified \(o(n)\) allowance in a rate theorem could absorb the entire logarithmic deficit.
\subsection{Sufficient profiles and their size}
In Theorem~\ref{th:edit}, replacing the auxiliary variable \(V=(S,W)\) by the entire vector of its allowed response values \((F_u(V))_u\) preserves the region exactly. A signal about the vector is a signal about the full input with the same information. In the reverse direction simulate the original signal conditional on the vector, reducing information by data processing and preserving the joint law with all relevant responses. The simulations apply cell by cell in the iid auxiliary problem.

The vector may still have exponential support. For parity under single overwrites to zero, each entry at position \(j\) equals the original bit there as a group element. The vector has exactly \(2^{b-2a}\) possible values under full support. More generally an abelian group with token names equal to group elements and a fixed overwrite recovers every marked letter from its corresponding singleton value. Bounded spatial influence alone does not make the whole response table small. A separate reduction of the posterior \textbf{comparisons} is possible, as shown in Section~\ref{sec:continuum}.

For fair binary parity and up to \(t\) overwrites, the worst error is \((1-z_2(R)^t)/2\). This follows by retaining the clean parity and predicting the parity of the replaced inputs, using Section~\ref{sec:order}. Thus \(R_t(D)=1-h_2((1-(1-2D)^{1/t})/2)\) for \(0\le D\le1/2\), and zero above it. For arbitrary finite abelian groups with \(t=2\), use Theorem B. The binary formula cannot be carried unchanged to a larger cyclic group, since even the zero-distortion rate changes to \(\log_2 g\).
For the local group problem of Theorem~\ref{th:edit} the histogram need not involve the full posterior simplex. Let \(h\) be the number of local nonempty requests and \(g=|G|\). For each posterior \(p\) on \(V\), the decision for a request \(u\) uses only the \(g\)-vector \(p\circ F_u^{-1}\). For independent queried letters, one such vector per letter suffices to compute the product law. Bin the \textbf{joint list} of these \(h\) vectors in a grid of coordinate width at most \(\gamma/g\). Then \[
 \ln K\le hg\ln(1+\lceil g/\gamma\rceil).
\] On a bin match every pertinent output law is within TV \(\gamma\). Changing one factor of the independent product changes Bayes risk by at most that amount by coupling. All histograms still group genuine posteriors on the full source, and no independent feasibility of the different marginals is assumed.

For fixed \(t,G\) and edit alphabet, \(h=O(b^t)\). For fixed target discrepancy use \(J=\max(t,2)\), choose \(\delta,\gamma\) small and take \(T\) proportional to \(Jhg\ln(1+\lceil g/\gamma\rceil)/(\delta^2\gamma^2)\). Then the required original-cell count \(B_0J^T\) is singly exponential in a polynomial in \(b,1/\delta,1/\gamma\). The relative rate slack on \(bR\) is harmless at fixed per-token slack by choosing \(\delta\) on that scale for bounded \(R\). This controls the number of cells in the finite test. The number of policies, original posterior dimension and computation for finding those policies can still be much larger. This is not a polynomial-time synthesis method.
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{affine.pdf}
\caption{Left, the two halves of the fair-bit example use mean rates $1$ and $1/5$ in one realization of the public choice. In the affine example a flat local allocation works after suffix conjugation. Right, exact three-state full-product success under two omissions, with and without raw exchangeability. The exchangeable curve jumps to one at lossless indexing.}
\label{fig:affine}
\end{figure}

\section{Finite minimax memory and learned four-state dynamics}\label{sec:finite}
\subsection{A minimax rule with no fitted weights}
Use the uniform \(S_3\) cursor with independent uniform start. Write \(Y\) for the final cursor, \(B_i\) for the single-omission answers, and \(Z_j\) for the residual sign bit. The \(Z_j\)'s are iid fair and independent of \((Y,B^n)\), because the conjugated actions are iid uniform permutations independent of \(Y\). A pair \(i<j\) needs sign \(j\) exactly when \(B_i\ne Y\).

Suppose the decoder is given only the exact clean and single answers, independent coins, and a further \(b\) bits per story. The criterion is the maximum \textbf{expected} error on any fixed pair. Public randomness is allowed. Write \(d^*(l,b)\) for the optimal mean fractional Hamming distortion on \(l\) iid fair bits with a book of at most \(2^b\) words. For every \(n\ge2\) the exact minimax pair error in this residual model is \[
                        \boxed{\frac23 d^*(n-1,b)}.
\]

\textbf{Lower bound.} Set \(i=1\) and average over \(j=2,\ldots,n\). On \(B_1\ne Y\) every correct answer uniquely determines the sign \(Z_j\). Any answer outside the two possible outcomes can be mapped to either sign without increasing sign error. Conditional on the full table \((Y,B^n)\) and public and decoder coins, each residual message specifies one word of \(n-1\) sign predictions for these queries. The source signs remain iid fair. Their mean error is at least \(d^*(n-1,b)\), even if the encoder uses all other variables. The conditioning event has probability \(2/3\).

\textbf{Upper bound.} Drop the unused first sign. Cyclically shift the remaining \(n-1\) signs by a uniform public offset and use an optimal Hamming book, reversing the shift on decoding. Every residual address then has error exactly \(d^*(n-1,b)\) by permutation invariance of the iid source. This is independent of all \(B_i\)'s and \(Y\). The calculation works for every fixed pair and every book with its own mean distortion. In particular, if a specific \(n\)-sign trellis is required, with each later sign decoded by its designated reconstructed coordinate, project out the coordinate assigned to site one, minimize the remaining Hamming cost by Viterbi, and randomize the assignment of the later sites cyclically. This is minimax among encoders into that fixed projected book and public permutations of its remaining sites. It makes no assertion that random trellises solve the unrestricted optimal-book search.

The argument is finite. It also explains why weighting by the total count of earlier affected partners can be harmful even if that weighted loss is minimized perfectly. Weighting by those counts optimizes the uniform-pair measure, whereas the single family anchored at \(i=1\) already supplies a matching lower bound for the fixed-pair minimax criterion.
The sphere-counting converse for \(l\) fair signs and \(K\) words gives \[
 \frac1l\sum_{r=0}^{l-1}
     \left(1-\frac K{2^l}\sum_{h=0}^r\binom lh\right)_+
       \le d^*(l,\log_2 K)
\] for integral \(K\), interpreting the right as the book-size version. This follows from the upper bound on the number of points within radius \(r\) of any reconstruction and summation of distance tails.

At \(l=511,\ b=128\) the implied fixed-pair success ceiling is \textbf{85.464\%}. If instead all \(942\) bits may be packed jointly, with \textbf{exact} clean and singleton recovery, the ceiling is \textbf{85.578\%}. To see the latter, fix all public and decoder coins. The recovery assumption holds simultaneously on every supported input up to a null set by finiteness. Each possible \((Y,B^n)\) table needs at least one message and distinct tables need disjoint message sets. There are \(3^{512}\) tables with \(B_1=Y\), and \(2\cdot3^{512}\) others, all equiprobable. The average number of residual messages over the others is at most \[
 K_*=\frac{2^{942}-3^{512}}{2\cdot3^{512}} .
\] Apply the same bound conditionally, then use convexity of the displayed left side in \(K\) and monotonicity to insert \(K_*\). Neither numerical ceiling applies to the mean over all pairs or to a scheme allowed occasional singleton errors.
\subsection{A game against positional buckets}
The experiment uses the learned transition assignments, original Viterbi implementation, and original 512-token held-out stories. It reproduces the four seed-level control rows for each of five seeds, to absolute error \(10^{-13}\), after repeating 200 short brute-force path checks. Both books and trellises use the same 8,192 shared label bits plus a public coordinate permutation. Each story stores exactly \(942\) bits, actually serialized by the original routine. Temporary work, shared tables and model fitting are not charged to each story.

For the robust method split the later positions \(j=2,\dots,512\) into 16 contiguous buckets by the original 32-site blocks, omitting site 1. A bucket's loss averages uniformly over its later sites, and then uniformly over earlier sites. With \(w_j=\sum_{i<j}\mathbf1_{\{B_i\ne Y\}}\), the Viterbi cost for a sign error at \(j>1\) under bucket probability vector \(p\) is \[
               \frac{p_{a(j)}}{|a(j)|}\frac{w_j}{j-1}.
\] The first site costs zero. The equal-later baseline takes \(p_a\propto |a|\). An independent training split of 256 stories per seed learns a shared policy. Start at uniform bucket mass, perform 15 best responses using the 1024-state trellis and update by \(p_a\gets p_a\exp(6\,\mathrm{loss}_a)\) followed by normalization. Evaluate the last response, a uniform mixture of the 15 responses and a mixture minimizing training worst-bucket error over the resulting columns by linear programming. Mixture results integrate over the public choice exactly on each test story. At deployment the encoder needs one response per story and the decoder only the path. The trained weights are encoder parameters shared across stories. No weight header is needed to decode. Shared training costs and numerical weights are extra resources for the learned policy.

The best-response oracle uses weights rounded after multiplying by \(65536\cdot511\). The average weighted loss for any path changes by at most \(1/(2\cdot65536)\) from rounding. For each round its actual training weighted error minus \(1/65536\) is a lower bound on the empirical minimax loss, since it is within that tolerance of the exact minimum. Take the maximum of these lower bounds and compare with the linear-program mixture upper bound. After 15 rounds the empirical gaps across seeds were \(0.0000234\) to \(0.0000399\) in loss. The certificate concerns this training sample, fixed trellis, and bucket metric only. It cannot certify test performance.
Table entries are accuracies in percent. Early and late choose a later site uniformly within sites 2--128 and 385--512, respectively, then an earlier site uniformly. The seed minimum takes each seed's worst mean bucket then averages. The pooled minimum takes the worst bucket after averaging seeds. The 942-bit stories occupy 118 bytes with two padding bits under separate byte alignment.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}\toprule
Quantizer and cost & All pairs & Equal later & Early & Late & Seed min. & Pooled min.\\
\midrule
Random book, sign & 82.97 & 82.98 & 82.98 & 82.91 & 82.45 & 82.71\\
Random book, all pairs & 85.34 & 81.00 & 70.59 & 90.08 & 67.60 & 67.60\\
Random book, equal later & 83.01 & 83.09 & 83.26 & 82.90 & 82.47 & 82.64\\
Trellis, sign & 84.49 & 84.52 & 84.61 & 84.45 & 83.53 & 84.21\\
Trellis, all pairs & 86.89 & 82.36 & 71.20 & 91.60 & 67.66 & 67.66\\
Trellis, equal later & 84.56 & 84.59 & 84.63 & 84.55 & 83.58 & 84.33\\
Trellis, drop first sign & 84.51 & 84.54 & 84.59 & 84.49 & 83.44 & 84.29\\
Robust, last response & 84.63 & 84.58 & 84.38 & 84.73 & 83.95 & 84.20\\
Robust, uniform mixture & 84.62 & 84.58 & 84.39 & 84.73 & 83.98 & 84.24\\
Robust, fitted mixture & 84.63 & 84.58 & 84.36 & 84.75 & 83.95 & 84.23\\
\bottomrule\end{tabular}\end{center}
Relative to all-pairs weighting the robust uniform mixture recovered \textbf{13.19 percentage points} early and lost \textbf{2.26 points} on the pair mean. Relative to sign weighting its average within-seed minimum rose by \textbf{0.45 points} with a descriptive paired 95\% Student interval of {[}0.27, 0.64{]}. However, it lost 0.22 points on early answers and its pooled minimum was lower than the simple equal-later baseline. These are five paired seeds with an exploratory choice of metrics. Minima of noisy empirical buckets are biased downwards. Each story supplies heavily dependent pairs. This comparison does not support a broad claim of superiority for iterative weighting.
A separate test used 2,048 fresh iid fair sign vectors per seed and quantizer, with the first coordinate projected out. The predicted fixed-pair success under random cyclic shifts is one minus $2/3$ of the measured residual distortion. The trellis reached $84.538\%$ (descriptive 95\% interval across five seeds $84.521$--$84.554$), versus $83.000\%$ ($82.987$--$83.013$) for the random book. The $0.926$-point distance from the converse ceiling is an estimated upper bound on the optimality gap.
\subsection{When two-step supervision hides the wrong action}
Section 6 establishes two-step identification \textbf{within permutation-valued tables}. During training a real-valued product of generalized Householder factors is a larger model. Let \(k\ge3\) and let anonymous true token maps \(P_a\) range over all \(k\times k\) permutation matrices. Write \(U=\mathbf1\mathbf1^\top/k\) and \(C=2U-I\). In the row-vector convention the two-step target is \(P_aP_b\). The common reflection \(C\) commutes with every such matrix and satisfies \(C^2=I\). Hence \(P_a\) and \(CP_a\) give identical two-step outputs on all starts. At every even length their products agree. At every odd length the reflected output on a one-hot start has the \textbf{correct} entry \(2/k-1\) and all other entries \(2/k\). Argmax always fails.

Both families lie in the closure of the model used below. Each orthogonal matrix fixing the uniform vector acts orthogonally on its \((k-1)\)-dimensional complement. It is a product of at most \(k-1\) reflections in that complement, by successively reflecting each image basis vector to the desired basis vector while fixing the previously aligned ones. A zero-strength update fills unused slots. The endpoints of logistic gates are understood as limits.
\begin{proposition}[Two-step stability]
Suppose the $P_a$ enumerate all $k$-state permutations, $A_a$ are real contractions fixing $\mathbf 1$, and $\max_{a,b}\|A_a A_b-P_a P_b\|_F\le\epsilon$. There is a common $S\in\{I,C\}$ such that
\[
 \max_a\|A_a-SP_a\|_F\le(3+3\sqrt2)\epsilon.
\]
\end{proposition}
\begin{proof}
At the true identity token let $Q=A_e$. Then $\|Q^2-I\|_F\le\epsilon$, and
\[
 \|A_a-QP_a\|_F\le\|(I-Q^2)A_a\|_F+\|Q(QA_a-P_a)\|_F\le2\epsilon.
\]
Moreover $\|QP_a-P_aQ\|_F\le\|Q(P_a-A_a Q)\|_F+\|(Q A_a-P_a)Q\|_F\le2\epsilon$. Let $Q_0$ be the average of $P_a^{-1} QP_a$. Squared distance from $Q$ to a uniform conjugate has mean $2\|Q-Q_0\|_F^2$ by group averaging, so $\|Q-Q_0\|_F\le\sqrt2\epsilon$. The average has constant diagonal and constant off-diagonal, fixes $\mathbf1$ and is contractive. Hence $Q_0=U+\alpha(I-U)$ and $\|Q_0^2-I\|_F\le(1+2\sqrt2)\epsilon$. Use $\min(|\alpha-1|,|\alpha+1|)\le|\alpha^2-1|$ to choose $S$, and add the three errors.
\end{proof}
To recover the table, compare the total squared distance to the nearest permutation over all tokens before and after left multiplication by \(C\). Choose the smaller and round each token to its nearest permutation. Neither the identity token nor the true token assignment is needed to run the rule. Different permutations are at Frobenius distance at least 2. For any permutations \(P,P'\), \[
 \|CP-P'\|_F^2=2k-4+2\operatorname{tr}(P^\top P')\ge2k-4 .
\] If \((3+3\sqrt2)\epsilon<\min(1,\sqrt{(k-2)/2})\), every token prefers the correct family and rounds exactly. The wrong family has per-token distance at least \(\sqrt{2k-4}-(3+3\sqrt2)\epsilon>(3+3\sqrt2)\epsilon\). At \(k=4\), the condition is simply \((3+3\sqrt2)\epsilon<1\). Identification here is about the full two-step matrix error, measurable when every start and pair has been observed noiselessly. An average loss alone does not supply this certificate without coverage.
\subsection{Fitting a Householder recurrence}
We used a tied linear recurrence with four states and 24 anonymous tokens, each a hidden permutation. For each token train three generalized Householder updates \[
 I-2\,\mathrm{sigmoid}(\beta)\, vv^\top,\qquad
 v=(w-\bar w\mathbf1)/\|w-\bar w\mathbf1\|_2 .
\] The three factors multiply in order. The model has 360 real parameters, fixes the uniform vector and has operator norm at most one per token. It is a key-and-gate specialization inspired by DeltaProduct with no additive value term. We implemented it directly in NumPy. This is a learned generalized Householder recurrence, without the full DeltaProduct architecture or its language-model training.

For each seed 803, 1799 and 2707 train from 65,536 independent examples showing a start, two tokens and the terminal state only. Every possible ordered pair and start occurred. Minimize mean squared error to the terminal one-hot via analytic gradients, L-BFGS-B, at most 300 steps, eight standard-normal starts. A centered finite difference check compares directional derivatives. The original selection rule minimizes training mistakes \textbf{after} ordinary nearest-permutation projection, breaking ties by continuous training loss then restart index. This selected an exact table in all three seeds, before applying the separate correction proposed above.

Across all 24 fits, standard rounding recovered 8 complete tables. The reflection test followed by rounding recovered \textbf{23 of 24}. The conservative criterion with constant 15 certified 21 runs, including every observed near-zero-loss case. In particular, each of 13 certified reflected fits scored 100\% on the 64 length-2,048 stories for its seed and 0\% on the corresponding length-2,047 prefixes when run as an unprojected real recurrence. The eight certified ordinary fits scored 100\% on both. The other three fits were uncertified, of which two recovered exactly after correction. One retained a wrong action. Thus the proposed fix handles an algebraic ambiguity, with a residual optimization failure. It was developed after observing the poor odd-length behavior. Restart counts share training data within each of three seeds.
The sharper criterion above gives the same count. As an exact baseline under complete coverage, the identity token is the unique row commuting with every column, since the symmetric group has trivial center. Its row reveals the table directly. The minimum counts per ordered pair and start were 7, 11 and 12 across the three seeds. The learned fits therefore test optimization and generalization in length under a supplied model class, with an elementary exact alternative.

Even with wrong entries, a centerless group of order $g$ admits deterministic recovery when fewer than $g/4$ entire two-step actions in each row are wrong. Fix an arbitrary anchor with true action $K$. In each row take the majority of the observed ratios $F_{ab}F_{\mathrm{anchor},b}^{-1}$ over columns $b$. More than half are correct, yielding $R_a=P_aK^{-1}$. Try each $k$ in the group against the anchor row $kR_bk$. Two different candidates agree only where $k'^{-1}kR_b=R_bk'k^{-1}$. These $R_b$ form an empty set or a coset of a proper centralizer, of size at most $g/2$. Nearest agreement identifies $K$. The companion enumeration exhibits two $S_4$ tables differing in twelve entries of every row. Taking half the disagreements from each yields ambiguity at six errors per row. This tolerance concerns whole actions under a row constraint.

\subsection{Omissions in 2,048-token stories}
Use the three originally selected projected tables, each tested on 64 independently sampled stories of length 2,048 with uniform starts. The code derives conjugated omission actions from the learned table. Direct teacher replays verified 19,392 clean, one-omission and two-omission comparisons on sampled positions. This is synthetic group tracking conditional on an exact projected model.

The clean answer and all singleton answers use \(2(2048+1)=4098\) bits. Given them, each remaining local map \(T_j\) is a permutation on three symbols, with inputs and outputs ordered by the natural order excluding \(Y\) and \(B_j\), respectively. Store 2,048 additional bits, for a total 6,146 bits per story, versus 9,393 bits for an exactly packed initial state and all 2,048 \(S_4\) actions. The shared 24-entry model table is separate. The matched book and trellis both use 2,048 shared \(S_3\) reproduction labels and the same public permutation per seed. A 256-word book covers eight symbols with eight bits per block. A 1,024-state trellis emits one six-way label per binary edge and has a free terminal state. The companion C++ implementation was verified on 160 instances by comparing against all 256 length-eight paths. The encoded path or book indices and all clean/single answers were serialized and decoded from bytes. The subset control packs the largest whole number of residual symbols fitting 2,048 bits and guesses identity elsewhere.

Let \(c_{jr}\) count earlier addresses whose singleton answer is the \(r\)-th residual input for \(T_j\). The cost of candidate label \(v\) is \(\sum_r c_{jr}\mathbf1_{\{v(r)\ne T_j(r)\}}\) under all-pairs weighting. Equal-later weighting divides it by \(j-1\) for \(j>1\) and sets cost zero at site one. Uniform weighting uses ordinary Hamming loss on all three images. The test used integer precision \(1/65536\) on equal-later costs. The equal-later comparison was chosen after seeing the three-state study.
At separate byte alignment, 6,146 logical bits occupy 769 bytes, with six bits of padding. Entries below are percentages. Early refers to later sites 2--512, late to 1,537--2,048. Each has a uniform earlier partner. Worst bucket is the minimum within each seed over 16 contiguous 128-site groups excluding position one, then averaged.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrr}\toprule
Code and cost & All pairs & Equal later & Early & Late & Worst bucket\\
\midrule
Single answers alone, 4098 bits & 50.00 & 50.01 & 50.02 & 50.00 & 49.42\\
Residual subset & 69.27 & 69.33 & 69.54 & 69.03 & 66.23\\
Book, uniform & 77.67 & 77.67 & 77.70 & 77.72 & 77.23\\
Book, all pairs & 81.88 & 74.35 & 56.31 & 90.13 & 51.65\\
Book, equal later & 77.77 & 77.81 & 77.98 & 77.83 & 77.26\\
Trellis, uniform & 81.09 & 81.11 & 81.17 & 81.05 & 80.44\\
Trellis, all pairs & 85.52 & 77.35 & 57.21 & 93.74 & 51.74\\
Trellis, equal later & 81.16 & 81.19 & 81.34 & 81.15 & 80.55\\
\bottomrule\end{tabular}\end{center}
The equal-later trellis gained 24.13 points on early answers relative to all-pairs weighting while losing 4.36 points on all pairs. Its worst-bucket improvement over uniform weighting was 0.11 points with a descriptive three-seed paired 95\% Student interval of {[}-0.18, 0.41{]}. This does not support a reliable gain over uniform for that criterion. The 15-round robust optimizer was tested on the original three-state problem, while this larger extension used the two fixed weighting controls and the normalized baseline. No claim of an empirical advantage over deployed LLM memory techniques is warranted.

\section{Relation to prior work and limits}
\smallhead{Decision problems and address order.}
The idea of a fidelity constraint on a compressed context is well established~\cite{compact}. Function random access coding explicitly asks for a later function of several selected bits~\cite{dm,bar}. Single-coordinate random access under a general message budget has geometric characterizations~\cite{rac}. In our model a finite set of potentially asymmetric losses shares one representation. We take a maximum over fixed increasing tuples and average over the source and coins. Results for uniform tuples or adversarially chosen words have different quantifiers.

In the Boolean case the task criterion is already a special case of the universal feature problem of Hu et al.~\cite{hu}, equation (2). Take the whole word as one input and a function for each tuple and task. The one-address case follows by simultaneous distortion coding~\cite{dembo} with a reproduction letter listing all actions, followed by a shared permutation. Soltanalian~\cite{solt} studies a task applied to each independent copy of a fixed experiment, including all nonzero parities of a fixed vector. The distinction here is the reduction of a growing family of cross-coordinate tasks to local representations at a hard storage budget.

The posterior cost is classical mutual information. Le Treust and Tomala~\cite{persuade} optimize over posterior distributions with an information budget in repeated persuasion. Empirical coordination~\cite{coord} supplies the type coding intuition. Higher-order correlation rounding~\cite{round} lets one decorrelate random tuples by conditioning on a small set. Ordered graph limits~\cite{orderon} and the representation of uniform subsequences by sorted letter--position pairs~\cite{gerst} supply precedents for keeping address order. The issue specific to the representation theorem is how to pass from decorrelation on sparse averages to one feasible coding policy valid on \emph{every} increasing tuple, including addresses that approach one another. The multiscale argument in Lemma~\ref{lem:ordered} supplies that step.

\smallhead{Sequence learning and retrospective queries.}
Group structured transitions and group composition have been learned before~\cite{keurti,chughtai}. Modern linear recurrent systems also target state tracking~\cite{delta}. Prefix-Monoid Excision~\cite{pme} and dynamic word products~\cite{dynamic} use stored interval products for efficient changes. Query latency and total retained bits are separate resources. In a preceding manuscript~\cite{past} we used minimal-ideal guards to characterize vanishing-error product storage and treated nonzero error when all edits fit a bounded interval. Here the multiplier in~\eqref{eq:local} retains the action order across arbitrarily separated intervals. The ordered risk theorem charges one error for the requested product rather than requiring each component to be individually decoded.

Permutation rate distortion depends on the specified metric~\cite{wang}. D'Ambrosio~\cite{permrac} treats the finite high-rate region for a single permutation observed before a random image request. Our residual problem has many iid permutations of fixed order. The address to be read from one is generated by an earlier omission, and the same message must continue to answer single omissions. The Gibbs calculation and binary rate-distortion function are standard techniques. The reduction to that residual channel requires accounting for the single answers even when only vanishing individual-address error is required.

\smallhead{What remains.}
The proofs charge retained bits. They neither optimize preprocessing nor bound the size of a training corpus for general representation synthesis. The finite tests can be too large to solve directly. The current experiments use small machines and CPU calculations. They establish a separation in a controlled learned system. They do not establish an improvement in language-model loss or an efficient replacement for attention. A practical extension would have to learn which local responses to preserve without a supplied finite transition system and evaluate them on a changing distribution of requests. The corresponding theory for dependent sources beyond the block construction, and for readers choosing addresses after seeing the representation, remains open.

\smallhead{Reproducibility.}
The companion files include the experimental design, seed-level results, post hoc extensions, numerical comparisons, independent small enumerations, prior-work records and source. In a separate implementation check on 31 finite transformation systems, 2,838,545 local and 141,057 prefix identities held. Of 12,534 full guarded replays, 11,904 used planted guards and 630 used iid strings. All passed, including 6,028 checks on singular systems with nonabelian local group. Reversing the factor order changed 2,123 answers. These are checks of the algebra. They do not estimate the error of the asymptotic coding scheme.

\end{document}